\documentclass[12pt,oneside,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=5.55in,textheight=8.12in,centering,headheight=16pt,headsep=19pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\definecolor{navy}{RGB}{15,62,87}
\definecolor{teal}{RGB}{13,87,85}
\usepackage[unicode,bookmarksnumbered=true,colorlinks=true,linkcolor=navy,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdftitle={Finite abelian groups from everywhere locally isomorphic number fields},pdfauthor={},pdfsubject={Arithmetic equivalence and motivic classes},pdfkeywords={number fields, permutation lattices, additive torsion, rational varieties}}
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\A}{\mathbb A}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\LL}{\mathbb L}
\newcommand{\OO}{\mathcal O}
\newcommand{\TT}{\mathcal T}
\newcommand{\sK}{K_0^{\oplus}}

\newcommand{\one}{\mathbf 1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Num}{Num}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Lat}{Lat}
\DeclareMathOperator{\CH}{CH}

\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\Sym}{Sym}

\allowdisplaybreaks[2]
\title[Finite groups from locally isomorphic fields]{Finite abelian groups from everywhere\\ locally isomorphic number fields}
\date{}
\begin{document}
\begin{abstract}
For every finite abelian group $D$ we construct number fields $K_a$, indexed by $a\in D$, in one metabelian Galois closure. They are isomorphic over every completion of the ground field, have isomorphic class groups and have equal regulators. Subtracting the class at zero from $[\Spec K_a]$ embeds $D$ additively in the Grothendieck ring of stacks and in the dimension completion. All products of two differences vanish. The same addition law holds for the integral permutation lattices in the split Grothendieck group, although the lattices are isomorphic over every ring of $p$-adic integers.

We also realize the group by rational Fano varieties of Picard number one in the two localized targets, and by rational blowups in the ordinary Grothendieck ring of varieties. The construction works over every number field. The proof combines a descent calculation over a commutative order with transitive permutation actions that preserve and detect the resulting relations. Cyclotomic ideal classes distinguish all the indices.
\end{abstract}
\maketitle
\tableofcontents

\section{The addition law}\label{sec:intro}

If two number fields become isomorphic over every completion of $\Q$, their Dedekind zeta functions agree. A finer comparison uses the classes of their spectra in a Grothendieck ring. For this comparison there are two different questions. Which differences can be distinguished? Which \emph{relations} can be enforced while keeping each representative a field?

For instance, to realize a cyclic group of order three, we seek three fields with classes $u_0,u_1,u_2$ satisfying
\[
 2u_1=u_2+u_0,\qquad u_1+u_2=2u_0,\qquad u_1\ne u_0.
\]
A pair with difference of order three would leave a geometric issue. The class $2u_1-u_0$ would still have to be represented by the spectrum of a field, with the same local algebras. For a product of cyclic groups there are also mixed sums to realize. We construct all the representatives in a single Galois extension.

\subsection{Statements}
Let $k$ be a field of characteristic zero. Put
\[
 R_k=K_0(\Var_k),\qquad \LL=[\A^1_k],\qquad M_k=R_k[\LL^{-1}],
\]
where $R_k$ uses the scissor relation and multiplication by fibre product. Write
\[
 S_k=M_k[(\LL^i-1)^{-1}: i\ge 1],\qquad C_k=\widehat M_k.
\]
Here $C_k$ is the completion for virtual dimension tending to minus infinity, with integral coefficients. Ekedahl's theorem \cite[Theorem 1.2]{Ek} identifies $S_k$ with the Grothendieck ring of finite type algebraic stacks with affine stabilizers. There are natural maps $R_k\to S_k\to C_k$. The second uses geometric series in $\LL^{-1}$.

\begin{theorem}\label{th:fields}
Let $k$ be a number field and $D$ a finite abelian group. There are finite extensions $K_a/k$, $a\in D$, of equal degree, with one common metabelian Galois closure $E/k$, satisfying the following properties.
\begin{enumerate}
\item For every place $v$ of $k$ the $k_v$-algebras $K_a\otimes_k k_v$ are mutually isomorphic. The fields have isomorphic ideal class groups, the same Dedekind zeta function and the same regulator.
\item For $T_a=\Spec K_a$ the rule
\[
 a\longmapsto x_a=[T_a]-[T_0]
\]
is an injective homomorphism from $D$ into the additive group of $S_k$, and remains so in $C_k$. Moreover $x_ax_b=0$ for all $a,b$ in these two rings.
\item Put $\Gamma=\Gal(E/k)$ and $\Omega_a=\Hom_k(K_a,E)$. The permutation lattices $\Z[\Omega_a]$ are isomorphic over $\Z_p$ for every prime $p$. In the split Grothendieck group of integral $\Gamma$-lattices the differences
\[
 [\Z[\Omega_a]]-[\Z[\Omega_0]]
\]
again give an injective homomorphism on $D$ and their pairwise tensor products as virtual classes vanish.
\end{enumerate}
One can require $E$ to be linearly disjoint over $k$ from any prescribed finite extension of $k$.
\end{theorem}

In particular the lattices for two different indices remain nonisomorphic on adding any common integral lattice. The split group imposes only direct sum relations. Passage to a group imposing arbitrary short exact sequences would require a separate analysis.

Here is a degree bound including the dependence on the parity of the cyclic factors. For $D\ne 0$ choose a decomposition and put
\begin{equation}\label{eq:orders}
 D=\bigoplus_{j=1}^d\Z/m_j,\qquad
 l_j=\begin{cases}m_j & m_j\text{ odd},\\2m_j&m_j\text{ even},\end{cases}
 \qquad n=\lcm_j l_j ,
\end{equation}
with $m_j>1$. For any distinct primes $q,r$ congruent to $1$ modulo $n$, the common degree in Theorem~\ref{th:fields} can be taken to be
\begin{equation}\label{eq:degree}
 b=(qr)^d\left(\prod_{j=1}^d l_j\right)^3 .
\end{equation}
The degree is an existence bound. No minimality is asserted.

\begin{theorem}\label{th:geom}
The fields in Theorem~\ref{th:fields} give the following families over $k$.
\begin{enumerate}
\item For each $u\ge1$ the varieties
\[
 Y_a=\Res_{K_a/k}\PP^u
\]
are smooth projective rational Fano varieties of Picard number one over $k$. They are mutually isomorphic over every completion of $k$. The differences $[Y_a]-[Y_0]$ realize the addition law and the zero products of Theorem~\ref{th:fields} in $S_k$ and $C_k$.
\item There are smooth projective rational varieties $X_a$ obtained by blowing up one projective space along varying smooth centers. They are mutually isomorphic over every completion of $k$. The rule $a\mapsto [X_a]-[X_0]$ gives an injective homomorphism with zero pairwise products already in $R_k$, and retains these properties in $M_k$, $S_k$ and $C_k$.
\item Within each of the three families $T_a,Y_a,X_a$ the Chow motives with $\Z_p$ coefficients are mutually isomorphic for each prime $p$, as are the rational Chow motives. The integral Chow motives in each family are pairwise nonisomorphic.
\end{enumerate}
\end{theorem}

The difference between the two geometric constructions matters. Distinct finite extensions up to $k$-isomorphism yield additively independent classes of their spectra in $R_k$, as recalled in Section~\ref{sec:marks}. Thus the assertion about $T_a$ cannot hold in that ring for $D\ne 0$. The blowups incorporate a common annihilating polynomial in the geometry. We do not assert that the field relations already hold in $M_k$.

There is a simultaneous form of the results. For any sequence $(D_i)_{i\ge1}$ of finite abelian groups one can choose families with linearly disjoint closures. With $A=\bigoplus_i D_i$, their field differences in $C_k$ admit all formal Laurent translates with coefficients in $A$ and exponents bounded above. They give an embedded copy of
\[
 A((\LL^{-1}))
\]
with zero multiplication. Section~\ref{sec:independence} specifies the topology and proves the analogous assertions for both geometric families.

\subsection{Background}
Gassmann's permutation criterion and Perlis's work \cite{Gassmann,Perlis} relate arithmetic equivalence to equality of rational permutation characters. Equivalence over integral coefficient rings asks for a different level of control on the same sets. The construction of Scott \cite{Scott}, the number fields of Prasad \cite{Prasad} and the local integral and solvable equivalences studied by Sutherland \cite{Suth} give several ways of making finer comparisons. For related geometric applications of integral permutation equivalence see \cite{AKMS}. In this paper the local integral isomorphisms hold simultaneously with local isomorphism of the fields. We arrange the latter by choosing the decomposition groups, separately from the module argument. For the problem of transitive permutation lattices in one genus see Guralnick and Weiss \cite{GW}. Failure of local integral equivalence to imply integral equivalence already occurs, as discussed in \cite[\S\S 1, 4]{Suth}, with earlier work of Hahn reported in \cite{Rog}. Our construction specifies an entire subgroup of differences in the split lattice group within a single genus.

On the geometric side, R\"okaeus \cite{Rok} studied the classes of tori attached to finite sets. Lin, Shinder and Zimmermann \cite[\S 2]{LSZ} used Gassmann equivalence to constrain equality after inverting $\LL$ for zero-dimensional schemes. The relation between Artin motives and permutation modules is developed in \cite{BG}. The finite sets in this paper have identical rational characters, and even all prime-field permutation modules agree. We use integral numerical cycles to recover a determinant that these comparisons lose.

The distinction between the different rings has a long history. Poonen \cite{Poo} constructed zero divisors and Borisov \cite{Bor} proved that $\LL$ itself can be a zero divisor. Ganz \cite{Ganz,Ganz2} constructed nilpotents in characteristic zero and studied square-zero classes in the completion. The use of isomorphic permutation lattices to compare tori and of series with unbounded torsion tests in \cite{Ganz2} is particularly relevant here. Becerra and Lupercio \cite{BL} obtained additive torsion of every finite order in characteristic zero, with independent copies and results on powers of $\LL$, using abelian surfaces and an integral determinant. Thus the abstract existence of finite additive subgroups is already known. Our question concerns realizing their full addition tables on connected finite schemes with a prescribed local comparison, and on locally isomorphic rational varieties. Our determinant comes from an unramified cyclotomic extension and sees the obstruction even on individual transitive permutation lattices.

\subsection{Structure of the proof}
Three passages need particular care.
\begin{enumerate}
\item A direct sum relation between auxiliary lattices yields an additive relation on virtual finite sets by means of tori. An integral coefficient extraction argument avoids division by any integer.
\item A family of line bundles on a commutative order supplies all the mixed addition laws. A unit alternating under a cyclic group accounts for the factor of two in \eqref{eq:orders}. Independent determinant tests prove the matching lower bound.
\item Induction to a larger group turns the virtual sets into differences of transitive sets. A restriction formula recovers exactly the original virtual sets. This separate formula prevents induction from erasing the lower bound.
\end{enumerate}
Throughout, $D=0$ can be treated by taking a single field $k$, projective space for the first family and a blowup at one rational point for the second. We use \eqref{eq:orders} from now on.

\section{Marks and integral permutation lattices}\label{sec:marks}

For a finite group $G$ let $B(G)$ be the Burnside ring of finite left $G$-sets. Its additive basis consists of the transitive sets $G/H$ up to isomorphism. Given a finite Galois extension of $k$ with group $G$, every such set $P$ yields a finite \'etale $k$-scheme. We use $[P]$ for its class and often suppress brackets in formulas transported from $B(G)$.

\subsection{Marks and induction}
For $H\le G$ the mark $m_H(P)=|P^H|$ defines a ring homomorphism to $\Z$. The full collection is injective. Indeed $m_H(G/U)$ vanishes unless $H$ is subconjugate to $U$, and on the diagonal one has $|N_G(H)/H|>0$. This gives a triangular matrix on ordering the conjugacy classes by size. In particular equality of all marks of actual sets gives an isomorphism of sets with action, by uniqueness of orbit multiplicities.

For $G\le \Gamma$, induction is additive. Its mark at $H\le\Gamma$ is
\begin{equation}\label{eq:ind}
 m_H(\Ind_G^\Gamma P)=
 \sum_{\gamma G\in(\Gamma/G)^H}
 m_{\gamma^{-1}H\gamma}(P).
\end{equation}
Indeed a fixed point must lie over a fixed coset, and the fibre over that coset carries the displayed conjugate action. Geometrically, for an extension $E/k$ with group $\Gamma$, induction is composition with $\Spec E^G\to\Spec k$. Restriction is base change to $E^G$. These descriptions follow by taking geometric points.

There is a useful distinction between the ordinary and localized rings here. For smooth projective $V$ take the finite Galois set of its geometric connected components. Blowing up along a smooth center of positive codimension preserves the components and the exceptional divisor has the same components as the center. Thus Bittner's presentation \cite[Theorem 3.1]{Bit} extends the rule to an additive map on $R_k$ with values in the Burnside group of finite continuous absolute Galois sets. It is a left inverse on finite \'etale classes, as in \cite[\S 2.2]{LSZ}. Inflation from $B(G)$ is injective since an equivariant bijection between inflated sets is already $G$-equivariant. In particular the subring of finite \'etale classes of $R_k$ has neither additive torsion nor nonzero nilpotents. The component map kills $\LL$ and gives no such left inverse on $S_k$.

\subsection{The marks for a genus}
Call $H$ $p$-hypoelementary if it has a normal $p$-subgroup $P$ with cyclic quotient of order prime to $p$. Allow $P=1$ and allow trivial quotient. Write
\[
 I(G)=\bigcap_{H\text{ cyclic}}\ker m_H,\qquad
 J(G)=\bigcap_{p}\ \bigcap_{H\text{ $p$-hypoelementary}}\ker m_H .
\]
These are ideals, with $J(G)\subset I(G)$. Subgroups and quotients of $p$-hypoelementary groups have the same property by intersecting or projecting the normal subgroup. Consequently $J$ is preserved by restriction, inflation and induction, the last by \eqref{eq:ind}.

\begin{lemma}\label{lem:mod}
For finite $G$-sets $P,Q$ the condition $P-Q\in J(G)$ is equivalent to
\[
 \Z_p[P]\simeq\Z_p[Q]\quad\text{as $\Z_p[G]$-modules for every prime }p.
\]
Equivalently one may use $\F_p$ at each prime. In particular $P-Q\in J(G)$ implies that restrictions of $P,Q$ to every hypoelementary subgroup are isomorphic as sets with action.
\end{lemma}

\begin{proof}
Fix $p$. We recall the species criterion for $p$-permutation modules in the form of Bouc and Th\'evenaz \cite[Proposition 2.18]{BT}. Over a sufficiently large finite splitting field of characteristic $p$, the split classes of these modules are distinguished by the values of Brauer characters on their Brauer quotients. More precisely the parameters are a $p$-subgroup $U$ and a prime-to-$p$ element $\bar s$ of $N_G(U)/U$. Although the species give separation after extension of coefficients to a characteristic-zero splitting field, the split group is torsion-free by Krull--Schmidt, so the separation holds on integral classes.

For a permutation module the Brauer quotient at $U$ has basis the $U$-fixed points of the set. In the invariant subspace each nonsingleton orbit sum is a transfer from a proper point stabilizer. Every proper transfer has zero coefficient on every fixed basis point since the index is divisible by $p$. This proves the assertion about the quotient. The Brauer character at $\bar s$ on this basis counts fixed points. Indeed each cycle of length $c$ contributes the sum of the $c$ roots of unity in characteristic zero, equal to zero unless $c=1$.

The result is $m_H$ for the inverse image $H$ of $\langle\bar s\rangle$ in $N_G(U)$. All $p$-hypoelementary subgroups occur this way. Equality of the species therefore gives an isomorphism over the finite splitting field. On forgetting scalars one obtains an isomorphism of the same positive number of copies over $\F_p$, so Krull--Schmidt gives the original isomorphism there. Conversely isomorphism implies equality of the corresponding marks.

An equivariant matrix over $\F_p$ has entries constant on the $G$-orbits in $Q\times P$. Lift each such entry once per orbit to $\Z_p$. Invertibility follows from its determinant modulo $p$. Reduction gives the reverse implication. For the final assertion all subgroup marks on a hypoelementary group agree, so triangularity applies.
\end{proof}

\subsection{A product relation before group completion}
We give a direct approximation argument to upgrade a pair of local isomorphisms to a global isomorphism on a suitable product. The argument permits one of the two comparisons to be merely rational.

\begin{proposition}\label{prop:product}
Suppose $X-Y\in I(G)$ and $P-Q\in J(G)$. Then the two sets
\begin{equation}\label{eq:products}
 (X\times P)\sqcup(Y\times Q),\qquad
 (X\times Q)\sqcup(Y\times P)
\end{equation}
have isomorphic integral permutation lattices.
\end{proposition}

\begin{proof}
By equality of the characters, identify the rational permutation spaces of $X,Y$ with $V$ and of $P,Q$ with $W$. This use of characters over $\Q$ can also be seen by base change to $\mathbb C$. The determinant polynomial on the rational space of equivariant maps is then nonzero and takes a nonzero value over the infinite field $\Q$. Write $L_X,L_Y,L_P,L_Q$ for the four integral lattices in these spaces. Empty factors are immediate, so we take the ranks to be positive.

Set $U=V\otimes W$, $L=L_X\otimes L_P$ and
\[
 \mathcal E=\End_{\Z[G]}(L),\qquad E_0=\End_{\Q[G]}(U).
\]
The order $\mathcal E$ spans $E_0$ by clearing denominators. The two lattices in \eqref{eq:products} lie in $U\oplus U$. Away from a finite set $S$ of rational primes they both become $(L\otimes\Z_p)^2$. At each $p\in S$ choose an equivariant map $g_p$ carrying $L_P\otimes\Z_p$ onto $L_Q\otimes\Z_p$ by Lemma~\ref{lem:mod}. Extending to $\Q_p$ makes it an automorphism of $W\otimes\Q_p$. For $h_p=1_V\otimes g_p$ the block matrix
\[
 \begin{pmatrix}h_p&0\\0&h_p^{-1}\end{pmatrix}
\]
carries the first lattice of \eqref{eq:products} onto the second at $p$. The second block acts on the factor involving $L_Y$ without changing $L_Y$.

Let $e_{ij}(a)$ denote an elementary unipotent block matrix. Over any associative ring and for an invertible $h$ the identity
\[
 w(h)=e_{12}(h)e_{21}(-h^{-1})e_{12}(h)
     =\begin{pmatrix}0&h\\-h^{-1}&0\end{pmatrix}
\]
gives $w(h)w(-1)=\operatorname{diag}(h,h^{-1})$. This factorization allows the entries of the word to be approximated independently. In a basis of $\mathcal E$, the ring $\mathcal E[S^{-1}]$ is dense in $\prod_{p\in S}(E_0\otimes\Q_p)$ by clearing the finitely many denominators and using the Chinese remainder theorem. Equivariance imposes linear equations and hence commutes with extending the ground field to $\Q_p$.

Approximate all six parameters simultaneously by this ring. The set of matrices carrying one given full $\Z_p$-lattice onto another is open, since in bases of the two lattices it is an integral general linear group. Thus sufficiently close approximation gives the required maps at every $p\in S$. At $p\notin S$ the word and its inverse preserve the reference lattice, by elementary unipotence. The resulting rational equivariant automorphism identifies the two global lattices because a full integral lattice is the intersection of its localizations inside its rational vector space.
\end{proof}

In particular the image of $J(G)$ in the split ring of integral lattices is killed by the image of $I(G)$. We next explain why the same statement holds on finite \'etale classes in $S_k$. This requires an implication from an actual isomorphism of lattices to a geometric equality.

\section{Separating the coefficients of the affine line}\label{sec:coeff}

Fix a Galois realization of $G$ over a characteristic-zero field $k$. We will use the coefficients in $B(G)$ of polynomials whose evaluations at $\LL$ are known geometrically. No injectivity of the map $B(G)\to S_k$ will be assumed.

\subsection{Symmetric powers}
For $x$ in $R_k$ let $\sigma_z(x)\in 1+zR_k[[z]]$ denote the Kapranov series \cite{Kap}. On quasi-projective varieties it is given by
\[
 \sigma_z([X])=\sum_{a\ge0}[\Sym^a X]z^a .
\]
Stratifying a symmetric power by the lengths on a closed part and its complement proves that cutting into pieces gives multiplication of series. Quasi-projective stratifications and common refinements thus define the series for all varieties. Taking the multiplicative inverse for negatives extends it to $R_k$.

\begin{lemma}\label{lem:shift}
For $j\ge0$ one has $\sigma_z(\LL^jx)=\sigma_{\LL^jz}(x)$. If $x,y\in R_k$ have the same image in $S_k$, then their symmetric power series have equal coefficients in $S_k$.
\end{lemma}

\begin{proof}
It suffices for the shift to take one affine coordinate and $x=[X]$ quasi-projective. Over the stratum of $\Sym^a X$ with support multiplicities $d_1,\dots,d_s$, order the distinct support points compatibly with these multiplicities. Over the resulting ordered configuration space the fibre coordinates in $\Sym^a(X\times\A^1)$ are the unordered affine coordinates at each support point. They form
\[
 \prod_{i=1}^s\Sym^{d_i}\A^1\simeq\prod_{i=1}^s\A^{d_i}
\]
by the coefficients of monic polynomials. To see the description on varieties, separate the locus of tuples in $X^a$ with a fixed partition of the labels into equal-coordinate blocks. After quotienting by permutations within each block one gets exactly the displayed description. The remaining permutations of equal-sized blocks act freely on the ordered configurations and linearly on the coefficient coordinates. Their finite \'etale quotient descends the product to a rank $a$ vector bundle on the stratum. These strata can be taken reduced throughout in characteristic zero. Summation gives the factor $\LL^a$ and iteration proves the first claim.

Put $w=x-y$ and choose a product $P(t)=\sum p_jt^j$ of factors $t$ and $t^i-1$ with $P(\LL)w=0$ in $R_k$. Then
\[
 \prod_j \sigma_{\LL^jz}(w)^{p_j}=1.
\]
Suppose all coefficients of $\sigma_z(w)$ of positive degree less than $b$ vanish in $S_k$. In degree $b$ the identity reduces in $S_k$ to
\[
 P(\LL^b)[z^b]\sigma_z(w)=0.
\]
This holds also for negative exponents $p_j$ by expansion of the inverse at constant term one. The multiplier is a unit since $b\ge1$. Induction proves $\sigma_z(w)=1$ over $S_k$.
\end{proof}

\begin{proposition}[Coefficient extraction]\label{prop:extract}
Suppose $c_0,\dots,c_a$ come from $B(G)$ and
\[
 \sum_{j=0}^a c_j\LL^j=0\qquad\text{in }S_k .
\]
Then all $c_j$ vanish in $S_k$.
\end{proposition}

\begin{proof}
For $b\ge1$ form the additive operation
\[
 \psi_b(x)=[z^b]\frac{z\,\frac{d}{dz}\sigma_z(x)}{\sigma_z(x)} .
\]
It uses no division by integers. Lemma~\ref{lem:shift} gives $\psi_b(\LL^jx)=\LL^{jb}\psi_b(x)$ and allows the operation on the image of $R_k$ in $S_k$.

On a finite $G$-set $P$ the symmetric powers are sets of multisets. Indeed this holds after splitting the finite \'etale scheme, with the indicated descent. The mark of the corresponding series at $H$ is
\[
 \prod_{O\in H\backslash P}(1-z^{|O|})^{-1}
\]
since a fixed multiset has constant multiplicity on each orbit. The logarithmic derivative in degree $b$ gives the sum of the sizes of those orbits whose size divides $b$. For $b$ prime to $|G|$, these are exactly the singleton orbits. Injectivity of all marks therefore yields $\psi_b(P)=P$ in the Burnside ring, with its multiset operations. The identity passes to the geometric classes and to virtual differences.

Now take $b=1+i|G|$ for $0\le i\le a$. The equations become
\[
 \sum_{j=0}^a (\LL^{j|G|})^i \LL^j c_j=0.
\]
The Vandermonde determinant is a product of differences of distinct powers of $\LL$. Each such difference is a unit in $S_k$, so all $\LL^jc_j$ vanish there.
\end{proof}

\subsection{Quasi-trivial tori}
For an integral $G$-lattice $M$ let $\TT(M)$ be the $k$-torus with that character lattice, using the fixed Galois realization. This is contravariant in $M$ by the usual descent equivalence \cite{Vos}. For a permutation lattice write $\TT_P=\TT(\Z[P])$, the Weil restriction of $\mathbf G_m$ from the \'etale algebra of $P$. It is the open part of a descended affine space cut out by requiring every split coordinate to be nonzero.

\begin{lemma}\label{lem:torus}
There is a monic polynomial $F_P(t)\in B(G)[t]$ of degree $|P|$ with
\[
 [\TT_P]=F_P(\LL),\qquad
 m_H(F_P(t))=\prod_{O\in H\backslash P}(t^{|O|}-1).
\]
If $P$ is nonempty its coefficient of degree $|P|-1$ is $-P$.
\end{lemma}

\begin{proof}
We give the support recursion for the class calculation of R\"okaeus \cite{Rok}. Set $F_\varnothing=1$. For nonempty $P$ define
\[
 F_P(t)=t^{|P|}
   -\sum_{[T]\in G\backslash\{T\subsetneq P\}}
               \Ind_{G_T}^{G}F_T(t),
\]
with $G_T$ the setwise stabilizer, and use coefficientwise induction. Indeed the stratum in the ambient affine space having support in the orbit of $T$ is the torus of $T$ over the stabilizer field, viewed by composition as a $k$-variety. This follows over a splitting field by fixing the nonzero coordinates and descending the union of their translates. Vector space descent gives the ambient class $\LL^{|P|}$.

Taking $H$-marks with \eqref{eq:ind} sums over $H$-stable supports. Each is a union of $H$-orbits. Including $P$ itself, the sum of the asserted products on these supports is the expansion of
\[
 \prod_{O\in H\backslash P}\big(1+(t^{|O|}-1)\big)=t^{|P|}.
\]
Induction proves the mark formula. The next coefficient below the leading one counts singleton orbits with a minus sign, proving the claim.
\end{proof}

\begin{corollary}\label{cor:square}
An isomorphism of integral permutation lattices gives equality of the associated finite \'etale classes in $S_k$. In particular the image of $I(G)J(G)$ is zero in $S_k$ and $C_k$.
\end{corollary}
\begin{proof}
The tori are isomorphic by descent, so take the next coefficient of their polynomials by Proposition~\ref{prop:extract}. Equal empty sets require no extraction. Apply Proposition~\ref{prop:product} to obtain the ideal statement.
\end{proof}

We need a variant that uses lattices presented as kernels. A potential mistake here would be to replace an exact sequence by a direct sum identity in the split lattice group.

\begin{proposition}\label{prop:kernel}
Let $M_i$ have presentations
\[
 0\longrightarrow M_i\longrightarrow \Z[P_i]
       \longrightarrow\Z[Q_i]\longrightarrow0 .
\]
If $\bigoplus_{i\in A} M_i\simeq\bigoplus_{i\in B} M_i$, for finite lists with repetitions, then
\[
 \sum_{i\in A}([P_i]-[Q_i])=
 \sum_{i\in B}([P_i]-[Q_i])\qquad\text{in } S_k .
\]
\end{proposition}
\begin{proof}
The corresponding exact sequence of tori presents $\TT_{P_i}$ as a $\TT_{Q_i}$-torsor over $\TT(M_i)$. The kernel torus is quasi-trivial. Over every field extension its first cohomology vanishes by Hilbert 90 and Shapiro's lemma \cite{Serre}. In particular the torsor has a section at the generic point of each irreducible locally closed piece. Spreading out and using noetherian induction gives piecewise triviality, whence
\[
 [\TT_{P_i}]=[\TT(M_i)] [\TT_{Q_i}] \quad\text{in }R_k.
\]
Taking products and cross multiplying now gives equality in $R_k$ of the classes of tori for the two sets
\[
 \coprod_{i\in A}P_i\sqcup\coprod_{i\in B}Q_i,\qquad
 \coprod_{i\in B}P_i\sqcup\coprod_{i\in A}Q_i .
\]
The sizes are equal by ranks. Extract the next coefficient as before. No cancellation of a torus class is needed.
\end{proof}

\section{Integral numerical cycles and completion}\label{sec:num}

The upper bounds just proved live in $S_k$. For lower bounds we use additive invariants directly on $C_k$. We give the details to specify what integral information is retained.

\subsection{The target group}
Fix a finite quotient $\Gamma$ of the absolute Galois group $\mathcal G_k$ and write $\Pi$ for its kernel. Let $\Lat(\Gamma)$ be the category of finitely generated free abelian groups with $\Gamma$-action. Write
\[
 B_\Gamma=\sK(\Lat(\Gamma))
\]
for its group completion under direct sum, with multiplication induced by tensor product over $\Z$. We do not need cancellation in this category. Two classes of objects coincide exactly when they become isomorphic after adjoining the same object to both.

For a smooth projective $V$ let $\bar V=V_{\bar k}$. We use the group $\Num^i(\bar V)$ of codimension $i$ cycles with integral coefficients modulo numerical equivalence. On a component of dimension $d$ this is the quotient by the left radical of the degree pairing with complementary cycles of codimension $d-i$. We take the direct sum over components if dimensions vary.

\begin{lemma}\label{lem:numerical}
The groups $\Num^i(\bar V)$ are finite free over $\Z$, with continuous Galois action through a finite group. The integral projective bundle and blowup decompositions of Chow groups induce equivariant direct sum decompositions on these numerical groups.
\end{lemma}

\begin{proof}
By the compatibility of cycle classes with products and degrees, the ranks over $\Q$ of all finite integral matrices of pairings are bounded by the dimension of the corresponding $\ell$-adic cohomology space. This is the usual finiteness argument for numerical cycles \cite{Kleiman}. Choose a pairing matrix with a nonsingular square minor of maximal size $s$. The $s$ complementary cycles in that minor define a map to $\Z^s$. Any cycle pairing trivially with them pairs trivially with every complementary cycle. Otherwise appending its row and a column giving a nonzero pairing would give a larger nonsingular minor. The induced embedding of the numerical group in $\Z^s$ proves the claim on the abelian group. A finite set of cycle representatives for generators is defined over a finite extension, giving continuity.

The integral formulas for Chow groups \cite[\S\S 3.3, 6.7]{Fulton} use pullback, pushforward and multiplication by fixed classes. The inverses may also be obtained by these operations. For a projective bundle the coefficient of the highest fibre power is recovered by pushforward, and after subtraction the other coefficients are recovered successively by multiplying by the relative hyperplane class and pushing forward. For a blowup the component from the base is recovered by pushforward. Pulling the remainder back to the exceptional divisor replaces its pushforward from that divisor by multiplication by minus the relative hyperplane class, by self-intersection. The exceptional summands start with powers $0$ through $c-2$ for a center of codimension $c$, so this leaves powers $1$ through $c-1$ within the projective bundle basis.

All these operations preserve numerical triviality by the projection formula or, equivalently, by transposing correspondences against complementary cycles. The decompositions therefore descend with their inverses. They are equivariant since the maps and hyperplane classes are defined over the ground field.
\end{proof}

\begin{proposition}\label{prop:num}
There is a continuous additive map
\[
 \nu_\Gamma:C_k\longrightarrow B_\Gamma((t^{-1}))
\]
satisfying $\nu_\Gamma(\LL x)=t\nu_\Gamma(x)$ and, on a smooth projective variety,
\[
 \nu_\Gamma([V])=\sum_{i\ge0}
       [\Num^i(\bar V)^\Pi]\,t^i .
\]
For a finite $\Gamma$-set $P$ its value on the corresponding \'etale scheme is $[\Z[P]]$ in degree zero.
\end{proposition}

\begin{proof}
Taking $\Pi$-invariants preserves direct sums and yields $\Gamma$-lattices, since subgroups of finite free abelian groups are free. For a blowup with smooth center $Z$ of codimension $c$ the additional terms in the polynomial are
\[
 (t+\cdots+t^{c-1})\nu_\Gamma([Z]).
\]
For the exceptional divisor the corresponding sum starts in degree zero. Thus the formula respects Bittner's relation, including disconnected centers by additivity. It gives an additive map on $R_k$. Applying the projective bundle formula to $V\times\PP^1$ proves the shift by $t$ on the generators and then on all classes. In particular the map extends to $M_k$ by inverse shifts.

For clarity, write $F_aM_k$ for the subgroup generated by $[W]\LL^{-j}$ with $j\ge0$ and $\dim W-j\le a$. The completion uses $a\to-\infty$. A variety of dimension $e$ has image of degree at most $e$. Indeed by resolution in characteristic zero \cite{Hir}, a dense open in each irreducible component can be compared with a dense open in a smooth projective model of the same dimension. Their complements are treated by induction on dimension. Consequently $F_aM_k$ maps into series of highest degree at most $a$. The latter filtration on the group of Laurent series bounded above is complete and separated, giving the required extension. Finite \'etale schemes have the stated numerical group by the pairing on geometric points.
\end{proof}

We only assert additivity and the shift in Proposition~\ref{prop:num}. It would be inappropriate to deduce multiplicativity from a tensor product formula for arbitrary numerical cycles. On finite sets alone the explicit value is multiplicative.

\subsection{A family of determinant tests}
Let $G\le\Gamma$, let $F$ be a number field and let $L$ be a $G$-lattice with commuting $\OO_F$-action, finite torsion-free as an $\OO_F$-module. To a $\Gamma$-lattice $U$ assign
\[
 \mathcal H_{G,L}(U)=\Hom_{\Z[G]}(\Res_G^\Gamma U,L).
\]
This is finite torsion-free over $\OO_F$ and hence projective, since $\OO_F$ is Dedekind. Exterior product in top rank gives an additive test on $B_\Gamma$ with values in $\Pic(\OO_F)$, written additively by taking the class of the determinant line. The determinant of the zero module is the trivial line. Explicitly, evaluation at a base point gives
\begin{equation}\label{eq:dettest}
 \Hom_{\Z[G]}(\Z[G/H],L)=L^H.
\end{equation}
Thus, after restriction, one takes the determinant of the direct sum of stabilizer invariants. We can apply this test coefficient by coefficient to Proposition~\ref{prop:num}. This makes it unnecessary to choose a multiplicative structure on a realization of all varieties.

\begin{remark}
In the ordinary ring, passage to the set of geometric components retained the entire finite set. In the completion, the numerical invariant on a finite \'etale scheme retains its split lattice class. Equality of the latter classes will be obstructed by a nonprincipal ideal, although the individual ideals become principal over each local ring.
\end{remark}

\section{Simultaneous twists of two affine actions}\label{sec:upper}

Use the integers $m_j,l_j,n$ from \eqref{eq:orders}. Dirichlet's theorem \cite{Dav} gives distinct primes $q,r$ equal to $1$ modulo $n$. Choose $\alpha\in\F_q^\times$ and $\beta\in\F_r^\times$ of exact order $n$. Let $A$ and $B$ be the additive groups of $\F_q$ and $\F_r$, respectively, and let $H=\langle s\rangle$ be cyclic of order $n$, acting on them by $\alpha$ and $\beta$. Set
\[
 G_0=(A\times B)\rtimes H,\qquad
 Z=\prod_{j=1}^d C_{l_j},\qquad G=Z\times G_0 .
\]
Write $\widetilde D=\bigoplus_j\Z/l_j$, use $z^a$ for the element of $Z$ with exponent vector $a\in\widetilde D$, and write $\delta:G_0\to\Z/n$ for the exponent of $s$. The projection $\widetilde D\to D$ is coordinatewise reduction. Its kernel is an elementary abelian two-group, possibly trivial.

Let $U,V$ be the affine sets of sizes $q,r$ with their respective translations and scalar actions. Unused factors act trivially. Let $W_a$ be the regular $Z$-set with $g\in G_0$ acting by translation by $z^{\delta(g)a}$. Centrality and $l_j\mid n$ make this well defined. We study
\begin{equation}\label{eq:Da}
 D_a=(U-\one)(V-\one)(W_a-W_0)\quad\text{in } B(G),
\end{equation}
where $\one$ is the one-point set. The subscripted symbol denotes a virtual set. The unsubscripted $D$ always denotes the given finite abelian group.

\begin{lemma}\label{lem:J}
All $D_a$ belong to $J(G)$.
\end{lemma}
\begin{proof}
Let $T\le G$ have nonzero mark on $D_a$. Its projection to $H$ must be nontrivial since otherwise the actions on $W_a$ and $W_0$ agree. If $T$ does not contain $A$, its order is prime to $q$ since $A$ is the unique Sylow $q$-subgroup of $G$ and has prime order. Averaging an orbit on $U$ gives a $T$-fixed point. It is unique, since some element acts with nonidentity scalar. This would give $m_T(U-\one)=0$. The same reasoning applies to $B$ on $V$.

Thus $T$ contains both translation groups. Commutation with an element having nonidentity scalar generates each entire translation group, as $\alpha^i-1$ and $\beta^i-1$ are nonzero for $i\ne0$ in $\Z/n$. Hence $[T,T]$ contains $A\times B$. A group with a normal $p$-subgroup and cyclic quotient has commutator a $p$-group. The two distinct primes exclude this possibility.
\end{proof}

\subsection{Descent to a commutative order}
Choose compatible primitive roots of unity and put
\[
 O=\Z[\zeta_{qr}],\qquad R=O^H,\qquad \Lambda=R[Z],
\]
where $s$ acts by $\zeta_q\mapsto\zeta_q^\alpha$ and $\zeta_r\mapsto\zeta_r^\beta$. The extension $O/R$ is a finite \'etale Galois algebra with group $H$. In fact the cyclotomic ramification theorem \cite[Ch.~2]{Wash} shows that inertia at $q$ fixes the $r$-part and inertia at $r$ fixes the $q$-part. As both projections of $H$ are faithful, relative inertia is trivial. No other finite prime ramifies. The invariant ring is the ring of integers of the fixed field. This verifies the assertion also at primes dividing $n$.

On the free rank-one module over $O[Z]$ define a semilinear $H$-action by
\[
 x\longmapsto z^a s(x)
\]
for the generator, where $s(x)$ acts on the coefficients. Let $B_a$ be the invariant module. Faithfully flat descent \cite{SGA1} makes $B_a$ invertible over $\Lambda$, with $B_0=\Lambda$. More explicitly, after tensoring over $R$ with $O$, the map $c\otimes x\mapsto cx$ identifies the resulting module with $O[Z]$ carrying the indicated descent datum. Multiplication gives an isomorphism
\begin{equation}\label{eq:mult}
 B_a\otimes_\Lambda B_b\simeq B_{a+b},
\end{equation}
since it intertwines the twists and becomes ordinary multiplication of free rank-one modules after the same faithfully flat extension.

\begin{lemma}\label{lem:split}
For any two invertible $\Lambda$-modules $I,I'$ there is an isomorphism
\[
 I\oplus I'\simeq \Lambda\oplus (I\otimes_\Lambda I').
\]
\end{lemma}
\begin{proof}
The rational algebra of $\Lambda$ is a product of number fields by commutativity and semisimplicity. Choose a rational generator of $I$ there and clear denominators to obtain $v\in I$ with finite cokernel for $\Lambda\to I$. Its cokernel is supported at finitely many maximal ideals. For each of them choose a nonzero residue in $I'/\mathfrak m I'$. The Chinese remainder theorem gives one element $w\in I'$ attaining all those residues.

The element $(v,w)$ generates a free summand locally at every maximal ideal, since at least one coordinate is a generator. The map it defines from $\Lambda$ is therefore injective with invertible cokernel. The sequence splits by projectivity, and the determinant of $I\oplus I'$ identifies the cokernel with $I\otimes_\Lambda I'$.
\end{proof}

Combining Lemma~\ref{lem:split} with \eqref{eq:mult} gives an actual isomorphism
\begin{equation}\label{eq:lines}
 B_a\oplus B_b\simeq B_{a+b}\oplus B_0.
\end{equation}
We also need triviality of the twists indexed by the kernel of $\widetilde D\to D$. It is important here that a trivialization be integral in the group ring even above two.

\begin{lemma}\label{lem:unit}
If $a$ maps to zero in $D$ then $B_a\simeq B_0$.
\end{lemma}
\begin{proof}
For $a=0$ this is clear. Otherwise $n$ is even and $(z^a)^2=1$. Write $\zeta=\zeta_{qr}$ and form
\[
 h_0=\prod_{0\le i<j<n}(s^i\zeta-s^j\zeta).
\]
The ratio of the two roots in each factor has order $qr$, since distinct powers of $s$ have distinct actions on both prime-order parts. Each difference is a unit by $\Phi_{qr}(1)=1$, which also follows by evaluating $\Phi_q(t^r)/\Phi_q(t)$ at one. The cyclic permutation of the $n$ roots has sign $-1$, so $s(h_0)=-h_0$.

The primes $q,r$ are odd. Thus $O/2O$ is a product of finite fields of characteristic two, whose unit group has odd order. Some odd power $h$ of $h_0$ is one modulo two and still satisfies $s(h)=-h$. Set $w=z^a$. Then
\[
 v=\frac{1+h}{2}+w\frac{1-h}{2}\in O[Z].
\]
It is a unit with inverse given by replacing $h$ by $h^{-1}$, as is seen by multiplying and using $w^2=1$. It satisfies $w s(v)=v$. Multiplication by $v$ intertwines the untwisted and twisted actions and is invertible over $O[Z]$, hence gives the required isomorphism on fixed modules.
\end{proof}

\subsection{The auxiliary lattice}
Write $I_U,I_V$ for the kernels of augmentation on the two affine sets, and set
\[
 M=I_U\otimes_\Z I_V,\qquad M_a=M\otimes_\Z\Z[W_a].
\]
The module $M$ has a useful description as an ideal of $O$. Identify $U$ with the translation group $A$ by using the origin. Evaluation of a generator at $\zeta_q$ gives a map $\Z[A]\to\Z[\zeta_q]$ with kernel generated over $\Z$ by the orbit sum. Its intersection with $I_U$ is zero since the orbit sum has augmentation $q$. The augmentation ideal maps onto $(1-\zeta_q)\Z[\zeta_q]$. The analogous result holds for $V$. The natural multiplication map
\[
 \Z[\zeta_q]\otimes_\Z\Z[\zeta_r]\longrightarrow O
\]
is surjective and an isomorphism by the equality of ranks. We obtain
\[
 M\simeq(1-\zeta_q)(1-\zeta_r)O,
\]
where the translations act by multiplication by the respective roots and $H$ acts semilinearly by its action on $O$.

The base change $O\otimes_R B_a$ is $O[Z]$ with the twisted action. Tensoring over $O$ with the ideal $M$ identifies the result with $M_a$ by the basis of $Z$. Here $A\times B$ operates on the ideal, $Z$ acts on the group ring and $H$ acts on both factors with the indicated semilinear structure. The isomorphisms \eqref{eq:lines} and Lemma~\ref{lem:unit} therefore give integral $G$-lattice isomorphisms
\begin{equation}\label{eq:isa}
 M_a\oplus M_b\simeq M_{a+b}\oplus M_0,\qquad
 M_c\simeq M_0\quad(c\in\ker(\widetilde D\to D)).
\end{equation}

To apply Proposition~\ref{prop:kernel} take
\[
 P_a=((U\times V)\sqcup\one)\times W_a,\qquad
 Q_a=(U\sqcup V)\times W_a.
\]
There is a short exact sequence
\begin{equation}\label{eq:exact}
 0\longrightarrow M_a\longrightarrow \Z[P_a]\longrightarrow
 \Z[Q_a]\longrightarrow0 .
\end{equation}
Indeed the row and column sums on the free module of $U\times V$ give all pairs of vectors with equal total. To see this, assign all but the final row total to entries of the final column, all but the final column total to entries of the final row, and then complete the corner. The kernel is $I_U\otimes I_V$, as follows by choosing the two origins to split the augmentations as abelian groups. Choose integers $c,d'$ with $cq-d'r=1$. Map the extra point to $c$ times the orbit sum on $U$ and $d'$ times that on $V$. This maps to one under the difference of totals and is invariant. Tensoring by $\Z[W_a]$ gives \eqref{eq:exact}.

\begin{proposition}\label{prop:law}
For every Galois realization of $G$ over a characteristic-zero field $k$, the assignment $a\mapsto D_a$ in $S_k$ factors through an additive homomorphism on $D$. Its image has zero pairwise products.
\end{proposition}
\begin{proof}
The virtual set $D_a$ is $(P_a-Q_a)-(P_0-Q_0)$. Apply Proposition~\ref{prop:kernel} to \eqref{eq:isa} using \eqref{eq:exact}. This proves $D_a+D_b=D_{a+b}$ and $D_c=0$ on the indicated kernel. Lemma~\ref{lem:J} and Corollary~\ref{cor:square} give the products.
\end{proof}

\section{Recovering every coordinate}\label{sec:lower}

We prove that no further identification occurs upon completion. The fields in the determinant calculation below are auxiliary coefficient fields and are independent of the realization of $G$ over $k$.

Let
\[
 L=\Q(\zeta_{qrn}),\qquad F=L^H,
\]
extending the action of $H$ by fixing $\zeta_n$. This is possible since $q,r$ are prime to $n$. As before $\OO_L/\OO_F$ is finite \'etale. Indeed inertia at primes of $n$ fixes the $qr$-part and meets $H$ trivially, and the previous argument applies at $q,r$. For each $j$ use the coefficient lattice $L_j=\OO_L$ with the following $G$-action.
\begin{itemize}
\item the generators of $A$ and $B$ multiply by $\zeta_q$ and $\zeta_r$,
\item $s$ applies its field automorphism,
\item $z^a$ multiplies by $\zeta_{l_j}^{a_j}$.
\end{itemize}
These rules respect the semidirect product since the field action has the prescribed conjugation on roots and fixes $\zeta_{l_j}$. They are $\OO_F$-linear. For $e\in\Z/l_j$ put
\[
 E_{j,e}=\{x\in\OO_L:s(x)=\zeta_{l_j}^e x\}.
\]

\begin{lemma}\label{lem:char}
The modules $E_{j,e}$ are invertible over $\OO_F$, and multiplication identifies $E_{j,e}\otimes E_{j,f}$ with $E_{j,e+f}$. The kernel of
\[
 \Z/l_j\longrightarrow\Pic(\OO_F),\qquad e\longmapsto [E_{j,e}]
\]
is precisely the subgroup of multiples of $m_j$.
\end{lemma}

\begin{proof}
The first assertions follow by descent of the free $\OO_L$-module of rank one under the action $x\mapsto\zeta_{l_j}^{-e}s(x)$. In particular $E_{j,0}=\OO_F$. The canonical multiplication map $\OO_L\otimes_{\OO_F}E_{j,e}\to\OO_L$ is an isomorphism. If $E_{j,e}$ is free, a generator $c$ is therefore a unit of $\OO_L$.

Complex conjugation commutes with every embedding of the abelian extension $L/\Q$. Thus $c/\bar c$ is an algebraic integer of absolute value one in every embedding, hence a root of unity by Kronecker's theorem. To recall the argument, the powers have uniformly bounded degree and integral minimal polynomials whose coefficients are bounded by the elementary symmetric function estimates on roots of modulus one. Only finitely many powers can occur.

For any root of unity $\xi$ in $L$ one has
\[
 s(\xi)/\xi\in\mu_{qr}.
\]
In fact the roots in $\Q(\zeta_{qrn})$ have order dividing $qrn$ if this integer is even and $2qrn$ otherwise. This follows from the degree formula for cyclotomic fields by adjoining an extra root and taking the least common multiple of the two orders. The factors supported on $n$ and any additional sign are fixed by $s$. On the other hand
\[
 \frac{s(c/\bar c)}{c/\bar c}=\zeta_{l_j}^{2e}.
\]
The groups $\mu_{qr}$ and $\mu_{l_j}$ have trivial intersection. Hence $l_j\mid 2e$, which is exactly $m_j\mid e$ by \eqref{eq:orders}.

For odd $m_j$ this proves the kernel assertion. For even $m_j$ the unit $h$ of Lemma~\ref{lem:unit} lies in $\OO_L$ and satisfies $s(h)=-h=\zeta_{l_j}^{m_j}h$. Every element of $E_{j,m_j}$ divided by $h$ belongs to $\OO_F$. Thus the class at $m_j$ is trivial, completing the proof.
\end{proof}

\begin{proposition}\label{prop:det}
Apply the determinant test \eqref{eq:dettest} to the integral permutation class of $D_a$, with coefficient lattice $L_j$. The result is $[E_{j,a_j}]$ in $\Pic(\OO_F)$. Consequently the homomorphism of Proposition~\ref{prop:law} is injective even in $C_k$.
\end{proposition}
\begin{proof}
Expand \eqref{eq:Da}. A term missing $U$ has $A$ in the stabilizer at every point, and one missing $V$ has $B$ there. In either case the stabilizer invariants of $L_j$ are zero since multiplication by a nontrivial root has no nonzero fixed vector. This leaves
\[
 U\times V\times W_a\ -\ U\times V\times W_0 .
\]
Each set is transitive under the translations together with $Z$. At the origins the stabilizers are $\langle s z^{-a}\rangle$ and $\langle s\rangle$. Their invariants are $E_{j,a_j}$ and $\OO_F$. Taking the determinant gives the asserted class. For the completed ring apply Proposition~\ref{prop:num} with quotient $G$ and then these tests to degree zero. By Lemma~\ref{lem:char} simultaneous vanishing forces the image of $a$ in $D$ to be zero.
\end{proof}

The tests go separately to the same ideal class group. They do not require independent ideal classes in that group. The $j$th test changes the $Z$-action, so that the classes it reads come from the $j$th coordinate alone. In particular repeated cyclic factors cause no loss of rank.

\section{A transitive realization with a restriction formula}\label{sec:trans}

To obtain fields we will need differences of transitive sets. The factor $W_a-W_0$ in \eqref{eq:Da} suggests inducing just two orbits to a group in which the other terms cancel. The next construction does this while allowing restriction to recover \eqref{eq:Da}.

\subsection{The larger group}
For each $j$ take copies $A_j,B_j$ of $A,B$ with the indicated identifications, and set
\[
 N_j=(A_j\rtimes\langle u_j\rangle)
        \times (B_j\rtimes\langle v_j\rangle)
        \times\langle z_j\rangle ,
 \qquad N=\prod_{j=1}^d N_j .
\]
Each of $u_j,v_j,z_j$ has order $l_j$. The first two act on their respective translation groups by $\alpha^{n/l_j}$ and $\beta^{n/l_j}$, of exact order $l_j$. The last generates a central factor. Their central factors together are our $Z$.

Define an action of $G_0$ on $N$. The group $A\times B$ acts by conjugation by its diagonal copy in the translation groups of $N$. On translations in each $N_j$ the element $s$ acts by $\alpha,\beta$, and elsewhere by
\[
 s(u_j)=u_j z_j,\qquad s(v_j)=v_j z_j,\qquad s(z_j)=z_j .
\]
These rules respect the orders, since $z_j$ is central of order $l_j$, and the conjugation relations, since the scalar actions commute. They respect commutation between the factors. Their $n$th iterate is the identity, so the rule for $s$ gives an automorphism. It conjugates the inner actions of translations to the corresponding scalar transforms. Thus the rules define a semidirect product
\[
 \Gamma=N\rtimes G_0,\qquad G=Z\times G_0\le\Gamma .
\]
Observe that $G$ need not be normal.

\begin{lemma}\label{lem:meta}
The group $\Gamma$ is metabelian. For $a\in\widetilde D$ the set $\Omega_a=\Ind_G^\Gamma W_a$ is a faithful transitive $\Gamma$-set of size \eqref{eq:degree}.
\end{lemma}
\begin{proof}
Let $N'=\prod_j(A_j\times B_j)$, viewed inside $N$. The subgroup generated by $N'$, $Z$ and $A\times B$ in the complementary copy of $G_0$ is abelian. Indeed the latter acts on $N'$ by conjugation by elements of the abelian group $N'$, and fixes $Z$. This subgroup is normal, as conjugating a complementary translation by $N$ changes it by an element of $N'$, and $s$ preserves the subgroup. The quotient is generated by the commuting images of $s,u_j,v_j$. This proves the derived length bound.

Identify $\Omega_a$ with $N$ with action
\begin{equation}\label{eq:omega}
 (x,g)\cdot_a y=x\,g(y)\,z^{\delta(g)a}.
\end{equation}
The formula defines an action because $Z$ is central and fixed by $G_0$. It is transitive since $N$ acts regularly. The stabilizer of $1$ consists of the elements $(z^{-\delta(g)a},g)$ for $g\in G_0$. This is the stabilizer of the origin in $W_a$ inside $G$, giving the induction assertion. The cardinality is $\prod_j(qr l_j^3)$.

An element in the kernel lies in the displayed stabilizer. Centrality then shows that its $G_0$ component acts trivially on all of $N$. Its action on the first translation group forces $\delta(g)=0$ by the exact order of $\alpha$. Now the diagonal translation defining its inner action must commute with $u_1$ and $v_1$. Their scalars are nonidentity, so both translation coordinates vanish. This proves faithfulness.
\end{proof}

\subsection{Induction and restriction}
Write $\Delta_a=\Omega_a-\Omega_0$ in $B(\Gamma)$.

\begin{proposition}\label{prop:indres}
The virtual sets satisfy
\[
 \Delta_a=\Ind_G^\Gamma D_a,\qquad
 \Res_G^\Gamma\Delta_a=D_a .
\]
In particular $\Delta_a\in J(\Gamma)$.
\end{proposition}
\begin{proof}
For induction expand \eqref{eq:Da}. The stabilizer in $G$ of the origins in $U\times W_a$ is generated by $B$ and $s z^{-a}$. Conjugation by $\prod_j u_j^{a_j}$ takes $\langle B,s\rangle$ to that subgroup, since each $u_j$ commutes with the complementary $B$ and
\[
 u_j s u_j^{-1}=s z_j^{-1}.
\]
Thus the transitive sets $U\times W_a$ and $U\times W_0$ become isomorphic after induction. Use the $v_j$ for $V\times W_a$. For $U\times V\times W_a$ the stabilizer is just $\langle s z^{-a}\rangle$ and either conjugation works. This cancels all terms except the difference of the two induced $W$-sets. Membership in $J(\Gamma)$ follows from Lemma~\ref{lem:J} and \eqref{eq:ind}.

For restriction take a subgroup $T\le G$. If its scalar projection is trivial the two actions \eqref{eq:omega} agree on $T$, and the mark of $D_a$ is zero. Suppose the projection is nontrivial. If $T$ misses $A$, the orbit averaging argument of Lemma~\ref{lem:J} gives a common fixed point on $U$. Conjugating by a translation of $A$ puts that point at the origin. Thus the $G_0$ projections $g$ of $T$ now have zero $A$ coordinate. For $w=\prod_j u_j^{-a_j}$ we then have
\[
 g(w)=w z^{-\delta(g)a}.
\]
Right multiplication by $w$ intertwines the action for index zero with that for index $a$. Indeed applying \eqref{eq:omega} to $yw$ cancels the final central factor. The marks agree and $m_T(D_a)=0$. If $T$ misses $B$, use the analogous product of $v_j^{-a_j}$.

In the remaining case $T$ contains $A$ and $B$. A fixed point in $N$ must centralize their diagonal copies. The centralizer equals $N'\times Z$, since the actions of the complements in each coordinate are faithful. On this subgroup the inner translations act trivially. A nontrivial scalar forces each translation coordinate of a fixed point to be zero. The surviving fixed points are precisely those of $T$ acting on $Z$ as $W_a$ or $W_0$, respectively. As each of $m_T(U-\one)$ and $m_T(V-\one)$ equals $-1$, the mark difference is $m_T(D_a)$. All marks have now been checked.
\end{proof}

\begin{corollary}\label{cor:trans}
Suppose $E/k$ is any Galois realization of $\Gamma$ in characteristic zero. In $S_k$ and $C_k$ the rule $a\mapsto \Delta_a$ factors through an injective homomorphism on $D$ and all products vanish. The analogous assertion holds in $B_\Gamma$ for the virtual permutation lattices.
\end{corollary}
\begin{proof}
Over $k'=E^G$ we have the $G$-realization in Proposition~\ref{prop:law}. Viewing a $k'$-variety over $k$ by composition gives an additive map $R_{k'}\to R_k$, commuting with multiplication by polynomials in $\LL$ by base change of affine space. Localizing this module map over $\Z[\LL]$ therefore carries the relations to $S_k$. On finite sets this map agrees with induction. The first identity of Proposition~\ref{prop:indres} gives the addition law. Products vanish by $\Delta_a\in J(\Gamma)$ and Corollary~\ref{cor:square}.

Apply $\nu_\Gamma$ to these additive identities in $C_k$. On finite sets the constant coefficients give exactly the additive relations of lattices, and tensor multiplication on permutation lattices gives the products. Restrict these lattices to $G$ and apply the determinant tests of Proposition~\ref{prop:det}. The second identity of Proposition~\ref{prop:indres} recovers all coordinates. This proves injectivity in the split group and hence also in $C_k$ and $S_k$.
\end{proof}

\section{Choosing the number fields}\label{sec:arithmetic}

We use the locally cyclic refinement of the solvable inverse Galois theorem, in the form explained by Sonn \cite[proof of Theorem 2.2]{Sonn}. Every finite solvable group occurs as a Galois group over $\Q$ with cyclic decomposition groups at every place. The input here is the construction in that proof, which applies to an arbitrary finite solvable group. The additional group-covering condition in the statement about polynomials with local roots is unnecessary for this input. For further work on the local condition see \cite{KK}.

\begin{lemma}\label{lem:avoid}
Let $\Gamma$ be finite solvable and $B_0/\Q$ finite Galois. There exists a Galois extension $E_0/\Q$ with group $\Gamma$ and cyclic decomposition groups, linearly disjoint from $B_0$.
\end{lemma}
\begin{proof}
Choose $t$ with $2^t>[B_0:\Q]$ and apply the preceding result to $\Gamma^t$. The $t$ coordinate subextensions are jointly linearly disjoint with cyclic decomposition groups, since the latter groups pass to quotients. Their intersections with $B_0$ are also jointly linearly disjoint. If each intersection were nontrivial, their compositum inside $B_0$ would have degree at least $2^t$. Take a coordinate with trivial intersection and use Galois disjointness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:fields}]
Let $k$ be the given number field. Choose $B_0$ to contain the normal closure of the prescribed extension of $k$ over $\Q$, hence also the normal closure $k^{\mathrm n}$ of $k$. Take $E_0$ as in Lemma~\ref{lem:avoid} for the metabelian group of Lemma~\ref{lem:meta}. Then $E=kE_0$ has group $\Gamma$ over $k$ and is linearly disjoint over $k$ from the prescribed extension, by comparing degrees over $B_0$. Its decomposition groups inject into those of $E_0/\Q$ under restriction and are cyclic, including at the archimedean places.

For each $a\in D$ fix one lift $\tilde a\in\widetilde D$, using zero above zero. Let $H_a\le\Gamma$ be the stabilizer of the identity in $\Omega_{\tilde a}$. Define
\[
 K_a=E^{H_a}=k E_0^{H_a}.
\]
Its degree over $k$ is \eqref{eq:degree}. The normal core of $H_a$ is trivial by faithfulness, so $E$ is precisely its Galois closure over $k$. In what follows we abbreviate $\Omega_{\tilde a}$ to $\Omega_a$ when indexing by $D$. Corollary~\ref{cor:trans} proves the two motivic assertions and the split lattice assertion. Lemma~\ref{lem:mod} gives the integral isomorphisms over each $\Z_p$.

At a place $v$ of $k$ fix a place of $E$ above it. The finite \'etale $k_v$-algebra $K_a\otimes_k k_v$ is classified by the restriction of its embedding set to the decomposition group. That group is cyclic, so the restrictions are isomorphic by Lemma~\ref{lem:mod}. This proves the full assertion on local algebras, including at ramified primes.

For the comparison of class groups and regulators we explain the reduction to absolute number fields. Set $P=\Gal(k^{\mathrm n}/\Q)$ and $P_k=\Gal(k^{\mathrm n}/k)$. The extension $E_0 k^{\mathrm n}$ has group $\Gamma\times P$ over $\Q$ by disjointness. The subgroup of $K_a$ is $H_a\times P_k$, with trivial core since both factors have trivial core. This is therefore a common absolute Galois closure. The absolute embedding sets are
\[
 \Omega_a\times(P/P_k).
\]
Their permutation modules over $\Z_p$ are isomorphic for every $p$, by tensoring the previous module isomorphisms with the common permutation lattice. Sutherland's comparison \cite[Proposition 3.4]{Suth}, using the class group theorem of Perlis \cite{Perlis2}, now gives equality of zeta functions, isomorphic class groups and equal regulators.
\end{proof}

\begin{remark}
For $k\ne\Q$ the absolute closure in this argument need not be metabelian. The asserted bound on derived length concerns the common closure over $k$. The absolute embedding sets are even pairwise nonisomorphic: stabilizers conjugate in the product would have conjugate first factors in $\Gamma$, excluded by the determinant tests.
\end{remark}

\begin{example}\label{ex:3}
Take $D=\Z/3$. We may use $n=l_1=3$, $q=7$, $r=13$ and scalars $2$ and $3$ respectively. Indeed $2^3\equiv1\bmod 7$ and $3^3\equiv1\bmod 13$, and neither scalar is one. This gives degree $7\cdot13\cdot27=2457$. The determinant on the twist at one is the line cut out by $s(x)=\zeta_3 x$ in $\Z[\zeta_{273}]$. Its cube is trivial by multiplication, and it cannot be free because $\zeta_3^2$ is not a $91$st root of unity. Thus the two relations in the opening example hold with three distinct classes in $S_k$ and $C_k$. All three fields are locally isomorphic. This example uses no alternating unit, as the parameter group already has odd order.
\end{example}

\begin{example}\label{ex:mixed}
For $D=\Z/2\oplus\Z/6$ use $(l_1,l_2)=(4,12)$ and $n=12$. Any two distinct primes $1\bmod 12$ suffice. The equality
\[
 [T_{(1,0)}]+[T_{(0,1)}]=[T_{(1,1)}]+[T_{(0,0)}]
\]
uses the direct sum identity \eqref{eq:lines} for two different central coordinates. The determinants in the first and second coordinate give classes of orders two and six, respectively, at $(1,1)$. Changing either lift by the corresponding $m_j$ multiplies its parameter by a central involution. Lemma~\ref{lem:unit} is what makes the motivic equality independent of these choices.
\end{example}

\section{Restrictions of projective spaces}\label{sec:fano}

We now transport the addition law to positive-dimensional rational varieties. The operation on a single class is nonlinear. Its restriction to the differences above can be controlled by the square-zero ideal.

\subsection{The polynomial of bounded multiplicities}
For a finite $G$-set $P$ and $u\ge1$ let
\[
 \mathcal B_{u,i}(P)=
 \left\{ f:P\to\{0,\dots,u\}:\sum_{x\in P} f(x)=i\right\},
 \qquad
 B_{u,P}(t)=\sum_{i=0}^{u|P|}[\mathcal B_{u,i}(P)]t^i.
\]
The group acts by permuting the arguments. The coefficients may be interpreted in $B(G)$ or any of the geometric rings. Let $Y(P,u)$ denote the Weil restriction of $\PP^u$ from the corresponding finite \'etale algebra.

\begin{lemma}\label{lem:bounded}
One has
\[
 [Y(P,u)]=B_{u,P}(\LL)\quad\text{in }R_k,\qquad
 B_{u,P}(t)=\frac{\sigma_t([P])}{\sigma_{t^{u+1}}([P])}.
\]
For $P\ne\varnothing$, the coefficients at degrees $1$ and $u|P|-1$ are $[P]$.
\end{lemma}
\begin{proof}
Over the splitting field the variety is a product of copies of $\PP^u$ indexed by $P$. Choose in each factor the standard filtration by coordinate linear spaces, whose successive differences are affine cells of dimensions $0,\dots,u$. Product cells are indexed by functions $f$ as above. The closure of a cell only involves cells of weakly smaller coordinate indices, so the union through any given total dimension is closed and invariant. The stabilizer of a cell permutes equal-dimensional factors and acts linearly on the affine coordinates after descent of the ground field. By vector space descent the cell descends to affine space over the stabilizer field. The orbit of cells contributes its associated finite \'etale class times $\LL^i$. This proves the first identity.

Write each multiplicity in a multiset uniquely as a remainder between zero and $u$ plus $u+1$ times another multiplicity. This is an equivariant decomposition proving the series identity. Finally total weight one picks out a single point, and the involution $f\mapsto u-f$ interchanges weights $i$ and $u|P|-i$.
\end{proof}

\begin{proposition}\label{prop:boundedlaw}
Let $(P_a)_{a\in D}$ be equal-size $G$-sets with $P_a-P_0\in J(G)$. Suppose $a\mapsto [P_a]-[P_0]$ is additive in $S_k$. Then
\[
 a\longmapsto B_{u,P_a}(t)-B_{u,P_0}(t)
\]
is additive in $S_k[t]$ and all its coefficients belong to the image of $J(G)$. In particular these polynomials have zero pairwise products.
\end{proposition}
\begin{proof}
Write $B_a(t)=B_{u,P_a}(t)$ temporarily. Since
\[
 [P_a]+[P_b]=[P_{a+b}]+[P_0]\quad\text{in } S_k,
\]
Lemmas~\ref{lem:shift} and \ref{lem:bounded} give
\[
 B_a(t)B_b(t)=B_{a+b}(t)B_0(t)\quad\text{in }S_k[[t]].
\]
For every hypoelementary subgroup, the restrictions of $P_a$ and $P_0$ are isomorphic by Lemma~\ref{lem:mod}. Such an isomorphism induces one on the bounded multiplicity sets in each weight. Hence each coefficient of $D'_a(t)=B_a(t)-B_0(t)$ lies in the image of $J(G)$. Corollary~\ref{cor:square} gives $D'_a(t)D'_b(t)=0$. Expanding the previous equation now yields
\[
 B_0(t)\big(D'_a(t)+D'_b(t)-D'_{a+b}(t)\big)=0.
\]
The constant term of $B_0$ is one, so it can be canceled as a power series. This gives the polynomial identity before evaluation at $\LL$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:geom}(1)]
Apply the proposition with $G=\Gamma$ and $P_a=\Omega_a$, evaluating the resulting polynomial identities at $\LL$. The degree-one coefficient of $\nu_\Gamma([Y_a])$ is $[\Z[\Omega_a]]$ by the shift property and Lemma~\ref{lem:bounded}. Hence injectivity follows from Theorem~\ref{th:fields}(3).

The restriction of the standard affine chart is affine space of dimension $u[K_a:k]$, and is dense after splitting and therefore over $k$. The Weil restriction is smooth, proper and geometrically integral by its split product description. Its anticanonical bundle pulls back over the splitting field to the external tensor product of $\OO_{\PP^u}(u+1)$ on every factor. This is very ample by the Veronese and Segre embeddings. Ampleness descends under a finite field extension, giving projectivity and the Fano property.

The geometric Picard group and the lattice of numerical divisor classes are free on the pullbacks of the hyperplane classes of the factors. The actions permute this basis transitively, so the invariant part has rank one. Numerical classes over $k$ inject after tensoring with $\Q$ into the geometric invariant part by the degree pairing, and the anticanonical class is nonzero there. Thus the Picard number over $k$ is one. Finally the local field algebra isomorphisms induce local isomorphisms of the restrictions by the base change property.
\end{proof}

\begin{remark}
The geometric Picard number of $Y_a$ is $[K_a:k]$. Thus the qualification on the ground field in the theorem is essential. The proof also identifies the coefficient at weight $u[K_a:k]-1$ of the numerical invariant. It is the same permutation class as at weight one, an observation useful for infinite Laurent sums.
\end{remark}

\section{Realizing the relations in the ordinary ring}\label{sec:blowups}

Retain $T_a=\Spec K_a$ and $x_a=[T_a]-[T_0]$, now regarded in $R_k$. Since $D$ is finite, a single product of the denominators inverted in $S_k$ annihilates all the expressions
\begin{equation}\label{eq:relations}
 x_a+x_b-x_{a+b},\qquad x_ax_b\qquad(a,b\in D)
\end{equation}
in $R_k$. This follows from the criterion for zero in a localization, followed by multiplication of the finitely many annihilators. We may increase the exponents to choose this product in the form
\[
 P(t)=t^e\prod_{j\ge1}(t^j-1)^{2b_j},\qquad e,b_j\ge0 ,
\]
where all but finitely many $b_j$ vanish. Put $h=2e+\sum_j 2jb_j$. Then $h$ is even and $t^hP(t^{-1})=P(t)$, even when $P$ has degree less than $h$.

\begin{lemma}\label{lem:poly}
With $p_i(t)=1+t+\cdots+t^i$ there are integers $c_i$ such that
\[
 P(t)=\sum_{i=0}^{h/2} c_i p_i(t)p_{h-i}(t).
\]
\end{lemma}
\begin{proof}
Polynomials of degree at most $h$ symmetric about $h/2$ are freely determined by their coefficients from zero to $h/2$. The polynomials $t^i p_{h-2i}$ for $0\le i\le h/2$ have triangular coefficient matrix with diagonal one in this range. For $i>0$ one has
\[
 p_i p_{h-i}-p_{i-1}p_{h-i+1}=t^i p_{h-2i}.
\]
The first polynomial of both lists is $p_h$, so successive differences give an integral change of basis.
\end{proof}

\subsection{A change of sign by complementary indices}
Let $V_i=\PP^i\times\PP^{h-i}$. For each $a$ form a disjoint union $Z_a$ by the following two rules for every $i$.
\begin{enumerate}
\item If $c_i>0$, take $c_i$ copies of $T_a\times V_i$.
\item If $c_i<0$, take $-c_i$ copies of
\[
 \left(\coprod_{b\in D,\ b\ne a} T_b\right)\times V_i.
\]
\end{enumerate}
Terms with $c_i=0$ are omitted. The result is smooth projective of pure dimension $h$. Since the sum over all $b$ is independent of $a$, the second rule precisely reverses the sign of a difference. Consequently
\begin{equation}\label{eq:center}
 [Z_a]-[Z_0]=P(\LL)x_a\qquad\text{in }R_k.
\end{equation}
The argument uses no virtual center. Every coefficient of either sign has been implemented by an actual smooth scheme of the same dimension.

Use the product polarization $\OO(1,1)$ on each factor $V_i$, pulled back to each piece. The associated complete linear system gives a closed embedding. Indeed over a common splitting field it assigns separate coordinate blocks to the disjoint components and uses the Segre embedding in each block. Closed immersions descend, and global sections commute with this field extension. Since the degrees of all $T_a$ are equal, the dimensions of the spaces of sections are independent of $a$. Choose identifications of their ambient projective spaces with one $\PP^N$ over $k$.

At each place $v$, every $T_a$ becomes isomorphic to $T_0$. Matching the factors for each $i$ gives isomorphisms of polarized centers over $k_v$, so the complete linear systems identify the embeddings by projective linear transformations. Increase the ambient dimension to any
\[
 M\ge\max(N,h+2)
\]
using a fixed linear inclusion. The transformations extend by choosing linear representatives and acting by the identity on a complementary vector space.

\begin{proof}[Proof of Theorem~\ref{th:geom}(2)]
Blow up $\PP^M$ along $Z_a$ to obtain $X_a$. The centers are smooth of codimension $c=M-h\ge2$. The blowups are smooth and projective, geometrically integral and rational since they are birational to projective space. The local linear isomorphisms lift to isomorphisms of blowups. The exceptional divisor is a projective bundle of relative dimension $c-1$, so \eqref{eq:center} gives
\begin{equation}\label{eq:blow}
 [X_a]-[X_0]=Q(\LL)x_a,\qquad
 Q(t)=(t+\cdots+t^{c-1})P(t).
\end{equation}
By \eqref{eq:relations} these differences are additive in $R_k$ and have zero pairwise products there. The multiplier $Q(\LL)$ is a unit in $S_k$ since
\[
 \LL+\cdots+\LL^{c-1}=\LL\,\frac{\LL^{c-1}-1}{\LL-1}.
\]
Its image is also a unit in $C_k$. Theorem~\ref{th:fields} gives injectivity in that last ring, hence in every preceding one as well.
\end{proof}

The blowups in this proof are only required to be rational and projective. The argument does not yield ampleness of their anticanonical bundles. Its advantage is the uniform choice of one polynomial for the entire group law.

\section{The comparison of Chow motives}\label{sec:motives}

We give details on coefficients. We use pure Chow motives and write $\mathbb T$ for the Lefschetz summand of the motive of $\PP^1$. All decompositions in this section can be made over $\Z$ before any change of coefficients. For a finite Galois set $P$ let $h(P)$ denote the motive of its \'etale scheme. These objects and their twists admit a simple description that is useful here.

\begin{lemma}\label{lem:artin}
For finite $\Gamma$-sets $P,Q$ and a coefficient ring $R$, isomorphism of $R[\Gamma]$-modules $R[P]\simeq R[Q]$ implies isomorphism of $h(P)$ and $h(Q)$ with coefficients in $R$.
\end{lemma}
\begin{proof}
Correspondences in degree zero have a basis consisting of the closed points of the product scheme. After splitting, the basis element for an orbit in $P\times Q$ is the matrix with ones on that orbit and zeros elsewhere. These matrices are a basis for equivariant maps because an equivariant matrix has entries constant on each orbit. After splitting, composition is matrix multiplication, and the orbit matrices remain independent over any coefficient ring. Thus inverse maps give inverse correspondences. This is the finite-set description of Artin correspondences, cf.\ \cite{BG}.
\end{proof}

\begin{proposition}\label{prop:weil}
There is an integral decomposition
\[
 h(Y(P,u))\simeq
 \bigoplus_{i=0}^{u|P|} h(\mathcal B_{u,i}(P))\otimes\mathbb T^{\otimes i}.
\]
\end{proposition}
\begin{proof}
This is the projective-space case of the Weil transfer calculation of Karpenko \cite{Kar}. We include a descent argument to address the use of integral coefficients. Put $Y=Y(P,u)$. Over a splitting field the product of the projective space decompositions has one Tate summand for each $f:P\to\{0,\dots,u\}$, of weight $\sum f$. The two correspondences for that summand use products of coordinate linear spaces of dimensions $f(x)$ and complementary dimensions $u-f(x)$. In a single factor their duality follows from the hyperplane intersection formula. In the product it follows by taking external products. Equivalently the diagonal of $\PP^u$ has class $\sum_{i=0}^u H_1^iH_2^{u-i}$ in the two hyperplane classes.

The collection of these linear spaces over the points of each $\mathcal B_{u,i}(P)$ descends to cycles over $k$ since the stabilizer of a label permutes equal factors. This yields the proposed maps in both directions, with no averaging of coefficients. Their composites are identities after splitting. Between the summands on the right, correspondences reduce to the finite-set calculation of Lemma~\ref{lem:artin}, or vanish between different weights, so restriction is injective.

For the other composite we need injectivity of restriction on $\CH^*(Y\times Y)$. The product is $Y(P\sqcup P,u)$. Filter it by the total dimension of cells as in Lemma~\ref{lem:bounded}. Each successive locally closed difference is a disjoint union of affine spaces over finite separable extensions. By homotopy invariance and localization for Chow groups, the closures of the cell orbits generate the Chow groups integrally. Their restrictions are orbit sums of distinct members of the product linear-space basis of the split Chow groups. The multiplicities are one since the extensions are separable and the cells are reduced and dense in their closures. Such orbit sums are independent over $\Z$. This proves injectivity and completes the verification of the diagonal identity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:geom}(3)]
For $T_a$ apply Theorem~\ref{th:fields}(3) and Lemma~\ref{lem:artin}. The rational comparison also follows from equality of permutation characters. For $Y_a$ the same arguments apply in each weight of Proposition~\ref{prop:weil}. Indeed the bounded multiplicity sets for two different indices restrict to isomorphic sets on every hypoelementary subgroup, by functoriality on bijections. Their permutation modules agree over $\Z_p$ for every $p$ by Lemma~\ref{lem:mod}, and also over $\Q$.

For $X_a$ the integral blowup formula is
\[
 h(X_a)\simeq h(\PP^M)\oplus
    \bigoplus_{i=1}^{c-1} h(Z_a)\otimes\mathbb T^{\otimes i}.
\]
For instance the Chow group maps used in Lemma~\ref{lem:numerical} and their inverses are correspondences giving these formulas on products with any smooth projective test variety, hence isomorphisms of motives by the identity principle \cite{Manin}. The motives of $Z_a$ agree over each of the specified coefficient rings by the construction of the centers and the projective bundle formula.

Finally an integral isomorphism of Chow motives of smooth projective varieties induces equivariant isomorphisms on their geometric numerical groups in all codimensions. Indeed the inverse correspondences preserve numerical triviality by adjunction. Hence the polynomials of Proposition~\ref{prop:num} would agree. They differ for the fields and the Fano varieties by the degree-zero and degree-one tests. For the blowups use \eqref{eq:blow}. The difference of numerical polynomials for $X_a$ and $X_b$ is
\[
 Q(t)\big([\Z[\Omega_a]]-[\Z[\Omega_b]]\big).
\]
The polynomial $Q$ is monic. Its leading coefficient therefore detects the nonzero lattice difference whenever $a\ne b$. This excludes an integral isomorphism in the third family as well.
\end{proof}

\section{Independent families and Laurent series}\label{sec:independence}

We finish by considering many groups at once. This also distinguishes the effect of a single comparison from that of a whole sequence of disjoint Galois realizations.

\begin{theorem}\label{th:many}
Fix a number field $k$ and a sequence $(D_i)_{i\ge1}$ of finite abelian groups. Put $A_*=\bigoplus_iD_i$. The families of Theorems~\ref{th:fields} and \ref{th:geom} can be chosen with jointly linearly disjoint closures $E_i/k$. There are additive injections with square-zero image
\[
 A_*[t]\lhook\joinrel\longrightarrow R_k,\qquad
 A_*((t^{-1}))\lhook\joinrel\longrightarrow C_k,
\]
intertwining multiplication by $t$ with multiplication by $\LL$. In the first map a coefficient at degree zero in $D_i$ is represented by a difference of the rational blowups for $D_i$. In the second, one can use the field differences directly. Alternatively one may use the Fano differences or the blowup differences with separate shifts of their exponents for each $i$.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{th:fields} inductively avoiding the compositum of all preceding closures. Denote the field differences by $x_{i,a}$ for $a\in D_i$. On every finite compositum the corresponding virtual sets lie in $J$ of the product group by inflation. Thus $x_{i,a}x_{j,b}=0$ in $S_k$ for all $i,j$ by Corollary~\ref{cor:square}. The same applies to all bounded multiplicity differences for the Fano families by Proposition~\ref{prop:boundedlaw}.

For the blowups choose the polynomial $P_i$ at stage $i$ to annihilate also the finitely many expressions
\[
 x_{i,a}x_{j,b}\quad(j<i,\ a\in D_i,\ b\in D_j)
\]
in $R_k$. This is possible by the preceding localized equality and the argument leading to \eqref{eq:relations}. Thus all the blowup differences, including across stages, have zero products already in $R_k$.

Write $y_{i,a}$ and $w_{i,a}$ for the respective Fano and blowup differences. Their images in $C_k$ are additive on each $D_i$. For the Fano family set $e_i=u_i[K_{i,0}:k]-1$ where $u_i\ge1$ is the projective-space dimension chosen at stage $i$. For the blowup family put $f_i=\deg Q_i$ using \eqref{eq:blow}. Consider the three choices of normalized coefficient
\[
 x_{i,a},\qquad \LL^{-e_i}y_{i,a},\qquad
 \LL^{-f_i}w_{i,a}.
\]
Each belongs to the image of $F_0M_k$. For the middle expression this follows by canceling the equal highest coefficients in the bounded multiplicity polynomials. For the last it follows from \eqref{eq:blow}. In every case the coefficient of the highest possible power, now degree zero in the finite \'etale Laurent polynomial description, is $x_{i,a}$. This uses Lemma~\ref{lem:bounded} and monicity of $Q_i$.

For any of the three choices let $\lambda:A_*\to C_k$ be the resulting sum on a finite-support element. For a series bounded above define
\[
 \Phi\left(\sum_{j\le m} a_jt^j\right)
       =\sum_{j\le m}\LL^j\lambda(a_j).
\]
The series converges by the uniform filtration bound, without a bound on the degrees of the fields. It is additive and all products vanish by continuity, since the products of finite sums vanish.

Suppose $a_m\ne0$. Let $I$ be its finite support and take the quotient $\Gamma=\prod_{i\in I}\Gamma_i$ associated to the compositum of the corresponding closures. The coefficient of $t^m$ in Proposition~\ref{prop:num} on the sum is the sum of the inflated permutation differences of this leading coefficient. Terms of lower exponent contribute zero by the filtration bound. Restricting the coefficient to a single $\Gamma_i$ kills all other differences because their two underlying sets have the same cardinality and trivial restricted action. The surviving difference is nonzero by Theorem~\ref{th:fields}(3). Thus $\Phi$ is injective. This argument works even if lower terms of the series involve infinitely many further quotients.

For $R_k$ use the unshifted $w_{i,a}$ with polynomial coefficients. The map is additive with square-zero image by construction. After passage to $C_k$ one obtains the last version of $\Phi$ by shifting the $i$th component of the polynomial by $t^{f_i}$. Only finitely many components occur, and these separate shifts preserve nonzero polynomials. This proves injectivity in $R_k$.
\end{proof}

\begin{corollary}\label{cor:kernel}
The kernel of the local comparison
\[
 C_k\longrightarrow\prod_v C_{k_v}
\]
contains a square-zero subgroup isomorphic to $A_*((t^{-1}))$ as in Theorem~\ref{th:many}. If the exponents of the $D_i$ are unbounded, this subgroup contains elements of infinite additive order which map to zero in the dimension completion of $M_k\otimes_\Z\Q$.
\end{corollary}
\begin{proof}
Base change is filtration preserving and continuous. It kills each field difference at every place, hence also every series. Choose $a_i\in D_i$ of unbounded orders and use $\sum_{i\ge1}a_it^{-i}$. Injectivity in Theorem~\ref{th:many} shows that no positive integer annihilates this element. Each partial sum maps to zero in the completion formed after rationalization. Continuity of the natural map from $C_k$, using the filtration induced by $F_jM_k\otimes\Q$, proves the claim.
\end{proof}

The field representatives in these results impose strict constraints on the examples. Within each finite family all local algebras agree, and each class has a connected representative of one common degree. The direct sum over disjoint closures preserves independence. It gives no single finite field representing an arbitrary infinite Laurent sum. Two further questions suggested by the construction are the minimum degree for a given addition table and the extent to which the torus coefficient identities can be obtained after inverting $\LL$ alone.

\end{document}